\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.06in,headheight=14pt]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{164C60}
\hypersetup{colorlinks=true,allcolors=ink,pdfauthor={Christopher D. Long},pdfkeywords={E-functions, Mahler functions, linear disjointness, Subspace Theorem, automatic numbers},pdftitle={Linear disjointness of E-values and Mahler values}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\overline{\mathbb Q}}
\newcommand{\E}{\mathcal E}
\newcommand{\M}{\mathcal M}
\newcommand{\OO}{\mathcal O}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\trdeg}{\operatorname{trdeg}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\smallhead}[1]{\smallskip\noindent\textbf{#1.}\enspace}
\allowdisplaybreaks
\begin{document}
\begin{center}
{\Large\bfseries\color{ink} Linear disjointness of \(E\)-values and Mahler values\par}
\medskip
{\large Christopher D. Long\par}
\medskip
{\small 22 December 2026 \enspace $\cdot$ \enspace \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\end{center}
\begin{abstract}
We prove that the field generated by broad Siegel \(E\)-values at algebraic arguments and the field generated by finite values of one-variable Mahler functions at algebraic points of the open unit disk are linearly disjoint over the algebraic numbers. The Mahler bases may be arbitrary integers greater than one. Thus transcendence degrees add for finite tuples, and any algebraically independent family of automatic numbers remains algebraically independent over the entire \(E\)-value field. The main tool is a positive-density Subspace Theorem for \(S\)-integers with coefficients in the \(E\)-value field at one complex place and coordinate forms elsewhere. Positive upper density of the indices of dyadic logarithmic scales allows us to fix the multidegrees of an auxiliary polynomial. A simultaneous Pad\'e approximation argument of Barez then yields a fixed space of polynomials to which we apply a nonvanishing lemma for varying hyperplanes.
\end{abstract}

\section{Statement and strategy}

A broad \(E\)-function is a series \(f(z)=\sum_{n\ge0}a_nz^n/n!\) over a number field, satisfying a nonzero linear differential equation over \(\A(z)\), for which the logarithms of the maximum of \(1\) and the conjugate sizes through index \(n\), and of the least common denominator through that index, are \(o(n\log n)\). A \(q\)-Mahler function is a power series over \(\A\), analytic near zero, satisfying
\[
 \sum_{j=0}^s a_j(z)f(z^{q^j})=0,\qquad
 q\in\Z,\ q\ge2,\quad a_j\in\A[z],\quad a_0a_s\ne0.
\]
One may always arrange the initial coefficient to be nonzero by splitting the equation into residue classes of exponents. Such functions continue meromorphically to the open unit disk by the equation. Write \(\E\) for the field generated over \(\A\) by broad \(E\)-values at algebraic arguments, and \(\M\) for the field generated over \(\A\) by the finite values of all these Mahler functions at algebraic arguments in the open unit disk.

\begin{theorem}\label{main}
The multiplication map \(\E\otimes_{\A}\M\longrightarrow\C\) is injective.
\end{theorem}
In particular, for finite tuples \(x\) from \(\E\) and \(y\) from \(\M\),
\[
 \trdeg_{\A}\A(x,y)=\trdeg_{\A}\A(x)+\trdeg_{\A}\A(y).
\]
Indeed, the monomials in any algebraically independent subtuple of \(y\) remain independent over \(\E\). Thus every transcendental Mahler value is transcendental over \(\E\). It follows also that \(\E\cap\M=\A\), since a common element outside \(\A\) would give two dependent elements \(1,x\) over \(\E\) independent over \(\A\).

\smallhead{Related work}
Barez \cite[Cor.~5]{Digits} states the conclusion for each irrational automatic number, including the algebraic independence of \(e\) and the Thue--Morse constant. We claim no priority for those cases. The separated logarithmic scales, concentration of multidegrees and passage to a fixed polynomial in \cite[Prop.~3 and \S5]{Digits} are especially close to the present argument. That proposition gives a proper algebraic exceptional set in a bounded window for integer points. Theorem~9 of that paper treats the real place over the field of rational broad \(E\)-values. Here Proposition~\ref{dense} treats \(S\)-integers over a fixed totally imaginary field, with a complex matrix over \(\E\) at one place. It gives a linear obstruction on a positive upper density of indices. We use an unweighted simultaneous approximation lemma from \cite{B} and prove it below. We do not use the box theorem of \cite{Digits}.

Adamczewski and Faverjon study relations and approximation for the two classes separately \cite{AFR,AFM} and linear disjointness among inequivalent Mahler classes \cite{AF2}. The assertion here concerns adjoining the entire external field \(\E\) to the joint Mahler algebra. Individual transcendence would not suffice. For algebraically independent \(u,t\) over \(\A\), for instance, \(t\) and \(t+u\) are independent over \(\A\) and each is transcendental over \(\A(u)\), but their difference lies in that field.

\smallhead{A separate subspace criterion}
Proposition~\ref{dense} applies without any Mahler hypothesis. At logarithmic scales \(T_j=2^j\), consider a sequence of nonzero \(S\)-integral points satisfying local bounds with uniformly negative total weight. If the indices have positive upper density, a single proper subspace contains the points on a subset of positive upper density. The weights may vary with the index. The proof uses density to find recurring patterns of separated indices, so the approximation problem in Lemma~\ref{pade} has a fixed matrix. Section~\ref{app} constructs a sequence from a putative mixed relation for which each fixed proper subspace occurs on a set of upper density zero. We make no claim of an unrestricted \(S\)-adic Subspace Theorem for these coefficients.

\section{A fixed space of approximants}\label{pad}

Let \(L\subset\mathbb R\) be the fraction field of the ring of values at \(1\) of rational-coefficient broad \(E\)-functions. We have \(\E=\A L\). Indeed, rescale the variable to evaluate at \(1\), then take coordinates of the coefficients in a rational basis of their number field. By the trace-dual basis formula these coordinate series are algebraic linear combinations of conjugate series, hence broad \(E\)-functions. In particular every finite subset of \(\E\) lies in a fixed finite extension of \(L\). Polynomial expressions and inverses in that subset stay in that same extension.

We record the simultaneous approximation argument of Barez \cite[Lemma 2, especially (8)--(9)]{B}, based on the differential construction in \cite{CFR}. We include the proof to specify the exponent and the independence of the subspace from the scale.

\begin{lemma}\label{pade}
For \(\Theta\in L^{R\times b}\), \(R>b\ge1\), and \(\epsilon>0\), there is a fixed nonzero rational subspace \(V\subset\Q^R\) which, for every sufficiently large real \(Q\), has a basis of integral rows \(v\) satisfying
\[
 \|v\|_\infty\le Q^{1+\epsilon},\qquad
 \|v\Theta\|_\infty\le Q^{1-R/b+\epsilon}.
\]
\end{lemma}
\begin{proof}
A nonzero rational left kernel gives the conclusion at once. Otherwise clear a fixed common \(E\)-value denominator. Write the resulting entries as \(c_{ij}f(1)\) with rational rows \(c_{ij}\) and a column of rational broad \(E\)-functions satisfying
\(\partial f=Sf\), where \(\partial=z^a d/dz\), \(a\ge0\), and \(S\) is a polynomial matrix over \(\Q\).
Here are details of the reduction. For each nonzero input take the column consisting of the function and its derivatives through one less than its minimal differential order over \(\A(z)\). Each such column is independent over \(\A(z)\) by minimality. Apply the broad desingularization theorem of Lepetit \cite[Thms.~12--13]{Lep} to each. All derivatives thus lie in a finite module over \(\A[z,z^{-1}]\) generated by the desingularized systems. By Noetherianity finitely many of the original derivatives generate their Laurent module. Relations expressing the other derivatives descend to \(\Q\) by taking the coordinate of \(1\) in a number field basis. A basis over the Laurent PID exists by torsion freeness. Multiply all basis elements by the same power of \(z\) to remove poles at zero. This preserves the Laurent module and gives the asserted system after clearing powers of \(z\). The usual closure properties here follow directly from the factorial coefficient bounds and differential finiteness. For example, division by \(z^d\) at a zero of order at least \(d\) introduces at most the denominator \(\mathrm{lcm}(1,\ldots,n+d)^d\) through index \(n\), of log size \(O_d(n)\).

Put \(A=\Q[z]\). Introduce row variables \(t_{ij}\) of the length of \(f\), with \(\partial t_{ij}=-t_{ij}S\). Send them by \(\tau\) to \(c_{ij}\Phi(z)\), where \(\partial\Phi=-\Phi S,\ \Phi(1)=I\). This is a differential substitution into rational Taylor series at \(1\). In each homogeneous degree \(l\) take the quotient by the kernel in that degree, obtaining a free finite \(A\)-module \(B_l\) of rank \(H_l>0\). Products between degrees are well defined. As \(H_l\) is polynomially bounded, for any small \(\eta>0\) one may choose \(l\) with \(RH_l/(bH_{l+1})\ge R/b-\eta\).

The rule \(\partial(t_{ij}f)=0\) ensures compatibility with differentiation. On \(B_l^R\) consider the differential map into \(b\) copies of \(B_{l+1}\) with entire coefficients,
\[
 \chi(U)_j=\sum_i (t_{ij}f)U_i .
\]
Here the target in each component is \(B_{l+1}\otimes_A\mathcal O(\C)\). The formula is injective on polynomial tuples. We do not assume that it stays injective after extending scalars. In fact after substitution at the germ level this is multiplication of the row \((\tau U_i)_i\) by the cleared constant matrix, since \(\Phi f=f(1)\). Compare rational Taylor coefficients and use absence of a rational kernel.

Among nonzero stable \(\Q(z)\)-subspaces of the source choose one maximizing \(r/e\), with \(r\) its dimension and \(e\) its image rank after extension to \(\C((z))\) at zero. Break ties by smallest \(r\). Injectivity on polynomial tuples gives \(e>0\), and \(r/e\ge R/b-\eta\). In an \(A\)-basis of its intersection with the polynomial module the connection is \(\nabla=\partial+A_1(z)\) with polynomial matrix, and the map has a matrix \(\Psi\) of rational broad \(E\)-functions. The latter assertion follows by writing products in the free module bases. If \(\partial+A_2\) is the polynomial connection on the target in those bases, then
\[
 \Psi\nabla P=(\partial+A_2)(\Psi P).
\]
This identity also explains why iteration costs only bounded order per differentiation at zero.

Choose \(1<\kappa<r/e\) as close to \(r/e\) as needed, above every smaller possible slope in this subspace. For a large integer \(M\), put \(J=\lfloor\kappa M\rfloor\). Seek a nonzero column \(P=\sum_{j<M}p_j z^j/j!\) such that the first \(J\) coefficients of \(\Psi P\) vanish in positions corresponding to \(e\) rows of \(\Psi\) independent over \(\C((z))\). In the factorial basis there are \(eJ<rM\) equations with integral coefficients of size \(\exp(o(M\log M))\) after clearing denominators, by the binomial product rule. The ratio of equations to excess variables is bounded. The box pigeonhole principle gives integral \(p_j\) of that same size. Cramer's rule expresses every other row via these rows with Laurent series multipliers whose pole orders are bounded by the order of a fixed nonzero minor. Thus every component has order \(\ge J-O(1)\). On each fixed disk,
\[
 \|\Psi P\|_{\sup}\le\exp(-\kappa M\log M+o(M\log M)).
\]
Indeed the factorial coefficients of index \(u\) are at most \(\exp(o(M\log M)+O(u)+o(u\log u))\). Sum from \(J-O(1)\) after dividing by \(u!\).

Write \(P_j=\nabla^j P\), and let \(H\) be their rational function span, of dimension \(h\). The first \(h\) form a basis, since a first dependence makes their span stable. Stable rational subspaces of the fixed connection admit polynomial bases over \(\Q(z)\) of uniformly bounded degree. To see this, in a disk at \(1\) use a fundamental matrix \(G\) of \(\nabla G=0\). A stable plane is \(G(z)\) times a constant plane wherever defined. Its Pl\"ucker ratios are quotients of constant linear combinations of minors of \(G\). Expand the finitely many minors in a basis of their \(\C(z)\)-span and clear a fixed denominator. A rational ratio is the ratio in any coordinate with nonzero denominator, hence of bounded degree. A graph chart now gives the claim.

Write \((P_0,\ldots,P_{h-1})=U_HT\) in such a basis. Poles of \(T\) at zero have bounded order by inversion of a minor. Write \(e_H\) for the rank of \(\Psi U_H\) over the Laurent series field. Any nonzero \(e_H\)-minor has bounded order at zero, since all such minors lie in a fixed finite-dimensional space of analytic germs. Use the corresponding \(e_H\) full rows of \(\Psi U_H\) and adjoin the coordinate rows complementary to the chosen columns to obtain a square matrix of determinant equal to that minor up to sign. After multiplication by \(T\) the selected rows vanish to order \(\ge J-O(1)\), by compatibility of the connections, and the rest have bounded pole order. Taking determinants gives \(\ord_0\det T\ge e_HJ-O(1)\). Thus \(e_HJ\le hM+O(1)\) by the degrees of the nonzero maximal minors of the iterate columns. Indeed \(\det T\) times any nonzero maximal minor of \(U_H\) is a polynomial of degree at most \(hM+O(1)\). The inequality gives \(h/e_H\ge\kappa-O(1/M)\). By the finite list of slopes this forces equality with \(r/e\), and the tie rule forces \(h=r\).

Consequently \(\det(P_0,\ldots,P_{r-1})\) has order \(k\le(r-e\kappa)M+O(1)\) at \(1\), by subtracting its order at zero from its degree. Differentiating the determinant \(k\) times proves that \(P_j(1)\), \(0\le j<r+k\), span \(\Q^r\). Indeed a differentiation replaces one column at a time by its successor, with the additional term minus the trace of \(A_1\) times the determinant.

Let \(C\) denote the \(A\)-basis matrix of the stable lattice in \(B_l^R\) and set \(\pi(u)=\tau(Cu)(1)\) for constant columns \(u\in\Q^r\). For \(v_j=\pi(P_j(1))^t\) and the cleared matrix \(\Theta_0\) we have
\[
 v_j\Theta_0=\left.\partial^j\big(\tau(\Psi P)^t\big)\right|_{z=1},
\]
using the substitution on entire coefficients as a map of germs at \(1\), with the target written as a column before transposition. This follows from compatibility of both connections with \(\chi\) and \(\tau\). The \(v_j\) span the transpose of the image of \(\pi\). The fixed image is nonzero. Otherwise every element of the stable lattice and every iterate would evaluate to zero, so all substituted component germs would vanish by their jets at \(1\), contradicting the degreewise quotient. Clear denominators by \(D^{j+1}(M-1)!\) with fixed integer \(D\). Put \(Q_M=M^M\). The integral images have size at most \(Q_M^{1+r-e\kappa+o(1)}\), since an iteration on polynomials of degree \(M+O(j+1)\) costs \(O(M+j+1)\) in coefficient sum norm. Their products with \(\Theta\) have size at most \(Q_M^{1-\kappa+r-e\kappa+o(1)}\). Indeed the substituted image of \(\Psi P\) is bounded by the disk estimate on a small disk at \(1\), and its \(j\)-th \(\partial\)-derivative costs at most \((Cj)^j\) by nested disks. The fixed initial denominator changes only the constant. Choose \(\eta\) small, then \(\kappa\) close to \(r/e\), and use \(\log Q_{M+1}/\log Q_M\to1\). Selecting a basis gives the lemma. In particular the exponent used here includes the \(+1\) from clearing the factorial denominator. The threshold depends on the fixed matrix \(\Theta\). No uniformity in a varying list of multidegrees is claimed.
\end{proof}

\section{Fixed polynomials on varying hyperplanes}\label{moving}

For a set \(I\subset\mathbb N\) put \(\bar d(I)=\limsup_{u\to\infty}|I\cap[1,u]|/u\). We will say an event is negligible if its index set has upper density zero. Finite unions of negligible events are negligible.

\begin{lemma}\label{mov}
Let \(P\ne0\) over \(\A\) be multihomogeneous of positive degrees \(r_1,\ldots,r_m\) in blocks of \(N\ge2\) variables. Suppose \(H_1,\ldots,H_m\) are hyperplanes varying algebraically on an irreducible variety over \(\A\), each nonconstant as a projective dual point. At the generic tuple, some partial derivative of \(P\) of weighted order at most
\[
 \sum_{h=1}^{m-1}r_{h+1}/r_h
\]
is nonzero on the product of the hyperplanes. Each differentiation in block \(h\) has weight \(1/r_h\), and \(r_1\ge\cdots\ge r_m\).
\end{lemma}
\begin{proof}
For one block a nonconstant family of linear forms cannot all divide a nonzero fixed polynomial over the algebraically closed constant field. For \(m\ge2\) work over the function field. Suppose all derivatives up to weight \(s=\sum_{h<m}r_{h+1}/r_h\) vanish on the product. Eliminate the last block at a cost \(r_m/r_{m-1}\) in the vanishing threshold. Indeed, fix a derivative in the earlier blocks of weight at most \(s-r_m/r_{m-1}\), substitute generic linear parametrizations of the earlier hyperplanes, and call the resulting polynomial in the last block \(B\). Take a derivation of the function field, fixing the parametrization indeterminates, for which a normalized defining form \(\ell_m\) has derivative not proportional to itself. Normalize one coefficient to \(1\), extend a nonconstant coefficient to a transcendence basis and differentiate in it. The derivation extends over the remaining finite separable extension and kills the last-block variables. The differentiation here acts on the coefficients of \(B\) before any substitution in the last block. Every coefficient derivative \(\partial^j B\), \(0\le j\le r_m\), vanishes on \(H_m\) by the chain rule, since only earlier blocks are differentiated and the original polynomial is constant over the base. More explicitly, extend the derivation by zero on the free parameters. Its \(j\)-fold action introduces at most \(j\) extra partial derivatives in the earlier blocks, each costing at most \(1/r_{m-1}\). All are therefore divisible by \(\ell_m\). If \(B\ne0\) has multiplicity \(t\) along \(\ell_m\), its \(t\)-th derivative modulo \(\ell_m\) is \(t!(\partial\ell_m)^t(B/\ell_m^t)\ne0\), a contradiction. Thus every coefficient polynomial in the last block has the reduced vanishing property. Repeat with a nonzero coefficient. In one block a fixed nonzero polynomial cannot have a nonconstant family of linear factors. This proves the assertion.
\end{proof}

\section{A subspace theorem on a positive density of scales}\label{density}

Fix a totally imaginary number field \(K\subset\C\) of degree \(D\), with one distinguished complex place \(v_*\) given by this inclusion. Write \(|\cdot|_v\) for the usual local absolute value extending that on \(\Q\), and \(d_v=[K_v:\Q_v]/D\), with the usual interpretation at infinity. Thus \(\sum_{v\mid\infty}d_v=1\). Let \(S\) be finite and contain all infinite places. At \(v_*\) use ordinary complex modulus even on coefficients outside \(K\). At \(v_*\) take an invertible \(n\)-by-\(n\) matrix \(A\) over \(\E\), and at every other place take \(A_v=I\). Put \(A_{v_*}=A\).

\begin{prop}[Positive-density Subspace Theorem]\label{dense}
Let \(T_j=2^j\). Suppose \(I\) has positive upper density and \(0\ne x_j\in\OO_{K,S}^n\) for \(j\in I\), with \(n\ge2\). Suppose there are uniformly bounded real weights \(c_{iv}(j)\), \(1\le i\le n,\ v\in S,\ j\in I\), and a fixed \(\rho>0\) such that
\begin{equation}\label{weights}
 |(A_v x_j)_i|_v\le \exp(c_{iv}(j)T_j),\qquad
 \sum_{v\in S}d_v\sum_i c_{iv}(j)\le-\rho .
\end{equation}
Then some fixed proper \(K\)-linear subspace contains \(x_j\) on a set of positive upper density.
\end{prop}

\begin{proof}
Assume every fixed proper subspace occurs negligibly. The strategy is to obtain vanishing for an entire space of auxiliary polynomials at each tuple of scales. Only after obtaining exact vanishing will we select a single polynomial to use at all tuples. We first replace the points by small spanning sets of hyperplanes. This is the exterior-power construction of Schmidt \cite{Schmidt} and Evertse--Ferretti \cite[\S\S11--14]{EF}, adapted here to fixed \(K\) and the distinguished complex matrix.

\smallhead{Successive minima}
Suppress \(j\) and write \(T=T_j\). On \(K^n\) impose the given bounds at finite places in \(S\) and integrality elsewhere finite. This gives a lattice in the archimedean product. Take the symmetric convex body given by the archimedean bounds and dilate it at every infinite place by the same real number. Let \(\lambda_i\) be the radii for \(i\) independent vectors over \(K\), in increasing order. Then
\begin{equation}\label{minima}
 \sum_i\log\lambda_i=-T\sum_{v\in S}d_v\sum_i c_{iv}(j)+O(1),\qquad
 |\log\lambda_i|\ll T .
\end{equation}
Indeed the lattice is a direct sum of fractional ideals. If \(v\mid p\) has ramification index \(e_v\) and residue degree \(f_v\), its lower bound on the additive valuation with uniformizer of order one is \(\lceil-e_v c_{iv}(j)T/\log p\rceil\). The logarithm of the ideal norm contribution is this integer times \(f_v\log p\). Rounding each finite valuation to the value group gives log covolume \(-DT\sum_{v\nmid\infty,\ v\in S}d_v\sum_i c_{iv}(j)+O(1)\). The log volume of the body is \(DT\sum_{v\mid\infty}d_v\sum_i c_{iv}(j)+O(1)\) by invertibility. In Minkowski's second theorem the ordinary real minima numbered \(D(i-1)+1\) through \(Di\) lie between \(\lambda_i\) and \(C_K\lambda_i\). For the lower bound use dimension over \(\Q\), and for the upper bound multiply each of \(i\) vectors by a fixed integral basis. Finally the product formula on one nonzero coordinate bounds \(\lambda_1\) below by \(\exp(-O(T))\), proving the remaining bounds.

Since \(\lambda_1\le1\), there is a gap at \(1\le k<n\) with
\[
 \log\lambda_{k+1}-\max(0,\log\lambda_k)\ge \gamma T
\]
for \(\gamma=\rho/(2n(n-1))\) and large \(j\), since \(\log\lambda_n\ge\rho T/n-O(1)\) and the \(n-1\) increments of the positive parts sum to \(\log\lambda_n\). Fix \(k\) on a positive upper density subset. Choose independent \(g_i\) attaining the ordered minima. Then \(x_j\) belongs to the span of \(g_1,\ldots,g_k\), since \(\lambda_{k+1}>\max(1,\lambda_k)\).

\smallhead{Exterior power}
Put \(p=n-k,\ N=\binom np\). Order the \(p\)-fold wedges of the \(g_i\) by increasing products \(\nu_a\) of the corresponding minima. The largest product comes from the last \(p\) indices, and \(\nu_{N-1}/\nu_N=\lambda_k/\lambda_{k+1}\). The first \(N-1\) wedges span a hyperplane \(H_j\). Fixing this hyperplane fixes the original \(k\)-plane, since it can be recovered as
\[
 \{u:u\wedge\textstyle\bigwedge^{p-1}K^n\subset H_j\}.
\]
Indeed, in the \(g_i\)-basis the excluded wedge is exactly the volume element in the quotient by that \(k\)-plane. This includes \(p=1\), with \(\bigwedge^0 K^n=K\). Thus each fixed \(H_j\) value occurs negligibly. The matrices for the wedges are \(B_v=\bigwedge^p A_v\). Write \(C_{av}\) for the sum of the original weights in row subset \(a\) of that exterior power, with row labels fixed independently of the ordering of columns. Finite row bounds are \(\exp(C_{av}T)\), and infinite bounds on column \(b\) are \(p!\nu_b\exp(C_{av}T)\).

\smallhead{Simultaneous row reduction}
At each infinite place scale rows by \(\exp(-C_{av}T)\) after applying \(B_v\). Perform Gaussian elimination on the first \(N-1\) columns in order, killing earlier pivot rows and choosing a largest remaining entry as pivot. The resulting local triangular columns \(e_{b,v}\) have sup norm \(\ll_N\nu_b\), since each elimination at most doubles the current norm. They have zero entries in all earlier pivot rows. For a fixed place the row permutation can depend on \(j\), which will be harmless because we round the final weights. Each original scaled column \(b\) equals \(e_{b,v}\) plus earlier columns in this triangular basis. Subtract integral multiples in \(\OO_K\) of the original, unreduced earlier wedge columns, going backwards from \(b-1\) to \(1\), to make all earlier coefficients in the triangular basis bounded at every infinite place. This works because the coefficient of \(e_{a,v}\) in original column \(a\) is \(1\), and \(\OO_K\) has bounded covering radius in the product of the infinite completions. More explicitly, let \(u_b\) be the unscaled global wedge columns and \(D_v\) the scaled local matrix. For column \(b\) maintain \(u=u_b-\sum_{a<t<b}m_tu_t\). At stage \(a\) approximate the tuple of coefficients of \(e_{a,v}\) in \(D_vu\) by one \(m_a\in\OO_K\) to bounded error, and replace \(u\) by \(u-m_au_a\). Triangularity leaves all coefficients with index greater than \(a\) unchanged. At a finite place each \(m_a\) has norm at most \(1\). This upper unitriangular operation therefore preserves both the finite row bounds and the span.

At each infinite place the row with pivot number \(a\) now has scaled size \(\ll_{N,K}\nu_a\) throughout, since only \(e_{i,v}\) with \(i\le a\) contribute there and \(\nu_i\le\nu_a\). The unused row has size \(O_{N,K}(\nu_{N-1})\). Thus we have a basis of \(H_j\) with uniform row bounds in the \(B_v\) coordinates. To the infinite weights add the corresponding \(\log\nu_a/T\), using \(\nu_{N-1}\) twice. The total weighted sum, up to \(O(1/T)\), becomes
\[
 \binom{n-1}{p-1}\left(\sum_v d_v\sum_i c_{iv}(j)
             +T^{-1}\sum_i\log\lambda_i\right)
 +T^{-1}\log(\nu_{N-1}/\nu_N)\le-\gamma+O(1/T).
\]
Here \(\prod_a\nu_a=(\prod_i\lambda_i)^{\binom{n-1}{p-1}}\) and the total archimedean local weight is \(1\). All weights are bounded. For large \(j\) absorb constants at cost below \(\gamma/4\) in the total and round upwards on a mesh of width below \(\gamma/(4N\sum_{v\in S}d_v)\). Pass to a positive upper density subset with one fixed array \(b_{av}\). Each basis vector \(w\) satisfies
\begin{equation}\label{hb}
 |(B_v w)_a|_v\le e^{b_{av}T},\qquad
 \sum_{v\in S}d_v\bar b_v=-\beta<0,\qquad
 \bar b_v=N^{-1}\sum_a b_{av}.
\end{equation}
All sums of place weights are over \(S\). The vectors are integral outside \(S\). All dependence on the places other than \(v_*\) now enters through coordinate bounds.

\smallhead{Blocks at fixed offsets}
Take \(C\ge1\) bounding all \(|b_{av}|\), put \(s_0=\sum_{v\in S}d_v\), and choose
\(0<\delta<\min(1/4,\beta/(8s_0(C+1)))\).
Fix an integer \(m\ge2\), sufficiently large as specified below, and a minimum separation \(g\) with \(2^{-g}<\delta/2\). There are fixed offsets \(0=a_1<\cdots<a_m\), separated by at least \(g\), such that \(j+a_h\) all belong to the current set for a positive upper density set of starting indices \(j\). Indeed, partition into intervals of length \(B\) so large that \((m-1)g/B\) is below half the upper density. On arbitrarily long prefixes a positive fraction of intervals contain more than \((m-1)g\) indices. Select greedily and pigeonhole among finitely many offset patterns.

Set \(r_h=2^{a_m-a_h}\) and \(U=2^{j+a_m}\), so \(r_h T_{j+a_h}=U\). The degrees are independent of \(j\). Consider all multihomogeneous polynomials of these degrees in \(m\) blocks of size \(N\), with \(D_0\) monomials. At a place \(v\), call a monomial with exponents \(u_{ha}\) exceptional if
\[
 \sum_h r_h^{-1}\sum_a u_{ha} b_{av}>m(\bar b_v+\delta).
\]
The fraction exceptional at any one place is at most
\(f_m=\exp(-m\delta^2/(2C^2))\).
Under uniform counting the block means are independent, bounded in \([-C,C]\), and have mean \(\bar b_v\) by symmetry, so the estimate follows from Hoeffding's inequality \cite[Thm.~2]{Hoeffding}. There is no dependence on the degree ratios.

\smallhead{Approximation in the distinguished coordinates}
Use only ordinary monomials nonexceptional at every \(v\in S\setminus\{v_*\}\), leaving \(R\ge(1-|S|f_m)D_0\) coefficients. In the coordinates \(Y_h=B_{v_*}X_h\), the coefficients of the exceptional monomials of \(P(B_{v_*}^{-1}Y_1,\ldots,B_{v_*}^{-1}Y_m)\) are linear expressions in these \(R\) coefficients. Their matrix entries lie in the fixed field \(L'\) obtained by adjoining the entries of \(B_{v_*}^{-1}\) to \(L\). This extension has finite degree \(d'\) independent of \(m\) and of the degrees. Expanding in an \(L\)-basis gives a matrix over \(L\) with at most \(d'f_m D_0\) columns.

Choose \(0<\eta<\beta/8\) and \(A_0>2C+1\). We want ordinary coefficients bounded by \(e^{\eta mU}\) and exceptional transformed coefficients bounded by \(e^{-A_0 mU}\). Choose \(m\) large enough that
\[
 \frac{1-|S|f_m}{d'f_m}> 3+4A_0/\eta .
\]
This choice precedes the selection of offsets. Apply Lemma~\ref{pade} with \(Q=e^{\eta mU/2}\) and slack \(1/2\). For a positive column count \(b\) the two exponents in units of \(mU\) are \(3\eta/4\) and \((3/2-R/b)\eta/2<-A_0\). For each sufficiently large \(j\) there is a rational basis \(\mathcal B_j\) of one \emph{fixed nonzero rational polynomial space} \(\mathcal V\), consisting of integral polynomials satisfying both bounds. The matrix in Lemma~\ref{pade} depends on the rounded weights, exterior power, field basis and offsets. None of these vary with the starting index. Fixed change-of-basis constants are absorbed by strict slack. If there are no exceptional transformed monomials, bypass the lemma and use the entire permitted space with its coordinate basis.

\smallhead{Vanishing by the product formula}
Take a basis polynomial at scale \(U\) and any partial derivative of weighted order \(\le m\delta\). Evaluate on the hyperplane bases at the corresponding offsets, allowing bounded integral linear combinations independently in each block. At \(v\in S\setminus\{v_*\}\) each surviving monomial contributes log absolute value at most
\[
 mU\big(\bar b_v+\delta+C\delta\big)+O(1),
\]
because deleting variables raises the weight by at most \(C\) times the weighted derivative order. Include the coefficient cost \(\eta mU\) at each infinite place. At \(v_*\) change coordinates first and use the chain rule within blocks. Ordinary transformed coefficients cost at most \(\eta mU+O(1)\). For exceptional monomials the log bound is at most \((C-A_0)mU+O(1)\) using the remaining degrees, so the same upper estimate holds there too. All constants are independent of \(j\) since the degrees are fixed. Outside \(S\) the result is integral. The weighted sum of log bounds is at most
\[
 mU(-\beta+s_0(1+C)\delta+\eta)+O(1)<0.
\]
The evaluated derivative belongs to \(K\) because the polynomial is integral in the original variables and the chosen grid is over \(K\). The transformed coefficients outside \(K\) are used solely to estimate its modulus at \(v_*\). Thus all evaluations vanish by the product formula in \(K\). Using grid coefficients \(0,\ldots,r_h\) in block \(h\) and interpolating shows that every such derivative vanishes identically on the product of hyperplanes.

For each tuple, the map taking a polynomial to these derivative restrictions is linear. Its kernel contains \(\mathcal B_j\) and hence \(\mathcal V\). Thus the conditions hold for any one fixed nonzero \(P\in\mathcal V\) on every sufficiently late tuple, even though the small integral bases vary. This is the point of the fixed-space assertion.

\smallhead{Contradiction}
Take a minimal closed subset over \(\A\) of the product of dual projective spaces containing the tuples on a positive upper density set. It is irreducible by finite subadditivity and Noetherianity. No projection is constant because each fixed hyperplane occurs negligibly, also after any fixed shift. The vanishing conditions are closed, as one sees by using graph coordinates for each hyperplane, so hold at the generic point. Lemma~\ref{mov} contradicts them since \(\sum_{h<m}r_{h+1}/r_h\le (m-1)2^{-g}<m\delta\).
\end{proof}

\smallhead{Alternative verification of nonvanishing}
One can omit Lemma~\ref{mov} by choosing \(\varepsilon=1/\lceil4/\delta\rceil\) and increasing \(g\) after choosing \(m\), before choosing the offsets, to ensure \(2^g\ge 2m^2/\varepsilon\). The concentration estimate is uniform in the offsets. Now use \cite[Prop.~12.1]{EF} with the fixed \(P\) above. Its degree ratio hypothesis (12.3) holds. Its height threshold (12.4) is a constant for each block. By Northcott's theorem the \(K\)-hyperplanes below each threshold are a finite set, and each occurs negligibly, even after shifting. Thus some sufficiently late tuple meets all height conditions. On any grids of the prescribed size the proposition supplies a nonzero derivative value of weighted order at most \(2m\varepsilon<m\delta\), contradicting identical vanishing. This check uses no lower rate of growth for the hyperplane heights.

\section{From Mahler iteration to small linear forms}\label{app}

\begin{proof}[Proof of Theorem~\ref{main}]
Clearing a common Mahler denominator in a putative nonzero kernel tensor and expanding in a basis of the first factors gives
\[
 \sum_{\ell=1}^s c_\ell u_\ell=0,\qquad
 c_\ell\in\E\ \text{linearly independent over }\A,\qquad u_\ell\ne0,
\]
where \(u_\ell\) are polynomials over \(\A\) in finitely many Mahler values. Arguments zero contribute only constants. At least one nonzero argument is needed.

\smallhead{Synchronized scales}
Index the input values by \(a\), with bases \(q_a\) and arguments \(\alpha_a\). For each \(T=2^j\) take \(T\le q_a^{n_a}<q_aT\) and \(z_a=\alpha_a^{q_a^{n_a}}\). For suitable constants \(0<b_0\le b_1\),
\[
 e^{-b_1 T}\le |z_a|\le e^{-b_0 T},\qquad h(z_a)=O(T)
\]
at the chosen embedding, with \(h\) the absolute logarithmic height. All are units outside a fixed finite set of places. There are representations
\begin{equation}\label{expansion}
 u_\ell=\sum_i y_i(j) f_{i\ell}(z(j)),\qquad
 y_i(j)\in K,\qquad h(y_i(j))=O(T)
\end{equation}
with fixed convergent power series near zero over a fixed totally imaginary number field \(K\), enlarged finitely as needed.

For the reduction at a singular starting point we use the finite-jet argument of Wachs \cite[Lemma~3.1]{Wachs}. We give the details needed for the simultaneous height bound. A zero input function can be discarded after substituting zero. The coefficients of each scalar solution lie in a finite extension, since for large index the term with the lowest power of \(z\) in \(a_0\) determines the next coefficient from earlier ones. Put the equation in companion form \(V(z)=A(z)V(z^q)\). Iterate a fixed number \(k\) of times into a small punctured disk where the solution and matrix are analytic. Clearing denominators in the desired component gives \(d(z)f(z)=B(z)V(z^{q^k})\) with polynomial data. If \(d\) vanishes to order \(b\) at \(\alpha\), take the Taylor coefficient of order \(b\) there. Since \(f(\alpha)\) is finite, this expresses it by derivatives of \(V\) through order \(b\) at \(\alpha^{q^k}\). Those derivatives obey an enlarged system by the chain rule. Its rational matrix at step \(r\ge k\) has logarithmic height \(O(1+q^r)\), and a product to step \(n_a-1\) has height \(O(q^{n_a})\) by the matrix height inequality. Here \(h_{\rm aff}(B)=h(1:\text{entries of }B)\), so in fixed matrix size \(t\) we have \(h_{\rm aff}(BC)\le h_{\rm aff}(B)+h_{\rm aff}(C)+\log t\). Expanding the fixed polynomials gives \eqref{expansion}.

\smallhead{A parameter variety with density}
Choose a minimal Zariski closed subset \(W\) over \(\A\) of the torus times affine space containing \((z(j),y(j))\) on a set \(I\) of positive upper density. It is irreducible, and every proper closed subset of it occurs negligibly on \(I\). In particular the selected points are dense in \(W\). The closure \(Z\) of its torus projection is a translate of a connected subtorus by Laurent's theorem \cite{Laurent}, since the projected sequence is dense and in a finitely generated subgroup. Indeed the intersection with that subgroup is a finite union of cosets, and the irreducible closure must equal one of the connected coset closures. Its dimension \(d\) is positive by decay of the coordinates.

In \(\A(W)\) choose a basis \(y_1,\ldots,y_r\) from the coefficient functions for their span over \(\A(Z)\). It is nonempty by \eqref{expansion}. Write each original \(y_i\) in this basis with coefficients rational on \(Z\). Clear one denominator \(D\), including all Laurent monomials, so that the coefficients in the expressions for \(D y_i\) are restrictions of ordinary polynomials. Applying these identities to \eqref{expansion} on the selected points gives
\[
 D(z)u_\ell=\sum_{i=1}^r y_i g_{i\ell}(z),\qquad
 g_i=\sum_\ell c_\ell g_{i\ell},\qquad
 \sum_i y_i g_i(z)=0
\]
on the sequence after removal of a negligible set. Here \(D\) is generically nonzero and the \(g_{i\ell}\) are convergent series with algebraic coefficients.

Identify nonnegative exponents whose monomial ratio is constant on \(Z\). Enlarge \(K\) once to contain the defining data for \(W,Z,D\) and the finitely many polynomial coefficients from clearing the denominator, before choosing any truncation degree. Each constant ratio belongs to this same field by evaluation at a single selected point. The classes lie in the character lattice of the subtorus, isomorphic to \(\Z^d\). Each class has finitely many nonnegative representatives, since a constant ratio forces \(b_0|\nu|\le b_1|\mu|\) for any two representatives, where \(|\nu|\) denotes total degree. Group coefficients in each series by these classes, including the constant ratios. Some \(g_{i_0}\) has a nonzero grouped coefficient. Otherwise independence of the \(c_\ell\) would give the same vanishing for every \(g_{i\ell}\), contradicting \(D(z)u_\ell\ne0\) by absolute convergence at late sequence points.

Take a subsequential limit \(w\) of \((-\log|z_a|/T)_a\) on \(I\). We use it only to define an order and do not restrict \(I\) to a convergent subsequence. The weight \(w\cdot\nu\) descends to the lattice since constant ratios have limiting weight difference zero. Break ties lexicographically in lattice coordinates. This gives a translation-invariant order with finitely many nonnegative exponents below each fixed weight. Let \(\mu\) be a minimum-degree representative of the first nonzero class of \(g_{i_0}\). Every sufficiently high total-degree truncation has the same first class and coefficient, since all representatives through this weight are eventually included.

\smallhead{The vector and the forms}
Write \(B_L\) for one representative per class attained in total degree at most \(L\), chosen of minimum degree with fixed tie breaking. Then \(|B_L|\asymp L^d\), by taking \(d\) independent coordinate characters for the lower bound and enclosing the lattice images in a box of side \(O(L)\) for the upper bound. Clear denominators by a common multiplier \(m_j\) of height \(O(T)\) so that \(Y_i=m_j y_i\) are integral. One may take the product of the positive leading coefficients of their primitive minimal polynomials. Discard the negligible set where any chosen \(y_i\) is zero. For a sufficiently large fixed \(L\) use
\[
 x_j=(Y_i z^\nu)_{i\le r,\ \nu\in B_{2L}},\qquad n=r|B_{2L}|.
\]
No fixed proper \(K\)-subspace contains these vectors on a set of positive upper density. Cancelling \(m_j\) in a linear equation would give an identity on \(W\), contrary to basis independence over \(\A(Z)\) and independence of distinct characters.

At \(v_*\) replace for each \(\lambda\in B_L\) the coordinate with index \(i_0\) and class \(\lambda+\mu\) by the form with value
\[
 z^\lambda\sum_i Y_i g_i^{[L]}(z),
\]
where the superscript denotes total-degree truncation at \(L\). Express every term using the constant ratios on \(Z\). Take \(L\ge|\mu|\). All classes required occur in \(B_{2L}\). These are fixed forms over \(\E\), and the replaced coordinates are distinct. In row \(\lambda\), a nonzero contribution to the replaced column \(\lambda'+\mu\) requires \([\lambda']+[\mu]=[\lambda]+[\nu]\) with \([\nu]\ge[\mu]\), so \([\lambda']\ge[\lambda]\). The diagonal entry is the nonzero leading grouped coefficient times a nonzero constant ratio. Thus the submatrix on the replaced columns is triangular with nonzero diagonal. The new matrix is invertible. Use coordinates at every other place.

\smallhead{Verification of the weights}
Start with weights \(T^{-1}\log|Y_i z^\nu|_v\) at all places in \(S\). They are bounded for fixed \(L\) by the height bounds. Their total weighted sum is at most \(C_1 n\), with \(C_1\) independent of \(L\), because the \(z_a\) are \(S\)-units. More explicitly,
\[
 \sum_{v\in S} d_v\log|Y_i z^\nu|_v
  =\sum_{v\in S} d_v\log|Y_i|_v\le h(Y_i).
\]
For each replacement at \(v_*\) the ratio of its absolute value to the original pivot absolute value is at most
\[
 C_L\frac{\max_i |Y_i|}{|Y_{i_0}|}
       \frac{\|z\|_\infty^{L+1}}{|z^\mu|}
 \le C_L\exp\!\big((C_2+b_1|\mu|-b_0(L+1))T\big).
\]
Here \(L\) is the truncation degree, unrelated to the coefficient field of Section~\ref{pad}. The exact relation changes the truncation into the negative Taylor tail. For \(\sigma\) the chosen representative of \([\lambda+\mu]\), the factor \(z^{\lambda+\mu}/z^\sigma\) is a fixed nonzero constant on \(Z\). All such factors for this \(L\) may be included in \(C_L\). The height bound gives \(C_2\) independent of \(L\). For large fixed \(L\) and then large \(j\), decrease each corresponding weight by \(b_0L/2\), even if the new evaluation vanishes. The total is now at most
\[
 C_1 n-d_{v_*}(b_0L/2)|B_L|,
\]
strictly negative for large \(L\), since \(|B_L|/n\) is bounded below. Proposition~\ref{dense} forces a fixed proper subspace on positive upper density, contradicting the construction.
\end{proof}

\section{An application to automatic numbers}
The individual case was stated by Barez \cite[Cor.~5]{Digits}. The joint assertion below preserves arbitrary previously known independence in a tuple.
\begin{cor}
Let \(\xi_1,\ldots,\xi_t\) be real numbers with automatic fractional digits in integer bases, allowing the digit bases and automata bases to differ. Any subtuple algebraically independent over \(\A\) remains algebraically independent over \(\E\). In particular \(e\) and any irrational automatic number are algebraically independent.
\end{cor}
\begin{proof}
For an automatic sequence \(a(n)\) in automaton base \(q\), the sequences \(a(q^e n+r)\), \(0\le r<q^e\), form a finite set. Split the ordinary generating series of each sequence into residue classes modulo \(q\). The resulting column \(F\) satisfies \(F(z)=A(z)F(z^q)\) with polynomial entries. Each component satisfies a scalar Mahler equation, since its iterates through order equal to the number of entries of \(F\) are linear combinations over \(\Q(z)\) of the entries of the final iterated column. Evaluating at the reciprocal of the digit base and adjusting the initial digit position shows membership in \(\M\). The assertion follows from Theorem~\ref{main}, transcendence of irrational automatic numbers \cite{AB}, and transcendence of \(e\).
\end{proof}

For a concrete infinite family put \(t_n\) equal to the parity of the binary digit sum of \(n\), and set
\[
 \tau_p=\sum_{n\ge0}\frac{t_n}{p^{n+1}}\quad (p\ \text{prime}).
\]
The Thue--Morse word is not eventually periodic. Indeed, for any candidate period \(b>0\), compare \(2^k-b\) with \(2^k\) for large \(k\). The former has digit sum \(k-s_2(b-1)\), where \(s_2\) denotes binary digit sum. Its parity alternates with \(k\), whereas the latter has digit sum one. Thus each \(\tau_p\) is irrational. By the independent-bases theorem of Adamczewski and Faverjon \cite[Thm.~2.3]{AF}, the family is algebraically independent. Consequently
\[
 \{e^{\sqrt p}: p\ \text{prime}\}\ \cup\ \{\tau_p:p\ \text{prime}\}
\]
is algebraically independent by Theorem~\ref{main} and Lindemann--Weierstrass. Indeed distinct prime square roots are rationally independent by the sign automorphisms of multiquadratic fields, so distinct exponential monomials have distinct algebraic exponents.

\smallhead{Scope}
The argument is qualitative. It uses neither a rate of convergence in a density statement nor an effective height threshold. It allows multiplicative relations among the bases or the arguments. It concerns one-variable Mahler functions with arbitrary integer bases and does not assert the corresponding claim for every multivariate transformation.

\end{document}